\documentclass[11pt]{article}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{XCharter}
\usepackage[latin,english]{babel}
\usepackage{newunicodechar}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{∣}{\ensuremath{\vert}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\else
\usepackage{fontspec}
\usepackage{newunicodechar}\newunicodechar{∣}{\ensuremath{\vert}}
\usepackage{polyglossia}\setmainlanguage{english}\setotherlanguages{latin}
\fi
\usepackage{microtype}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{setspace}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage[most]{tcolorbox}

\newtcolorbox{statement}[1][]{enhanced, breakable, colback=white, colframe=black!55, boxrule=0.6pt, arc=0pt,
  left=6pt, right=6pt, top=3pt, bottom=3pt, before skip=8pt, after skip=8pt,
  title={#1}, coltitle=black, colbacktitle=black!6, fonttitle=\small\bfseries}
\theoremstyle{plain}
\newtheorem{proposition}{Proposition}
\newtheorem{theorem}[proposition]{Theorem}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\leancommit}{bebdd1e}
\newcommand{\lean}[2]{\href{https://github.com/Commutator-IO/EulerArchivesProofs/blob/\leancommit/Euler/#1/#2.lean}{\texttt{Euler/#1/#2.lean}}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newcommand{\decl}[1]{\nolinkurl{#1}}
\newcommand{\q}[1]{«\,#1\,»}
\newcommand{\la}[1]{\textlatin{\emph{#1}}}

\title{Three squares prime to a prime: Theorem VI of Euler's memoir E445\\ (\emph{Novae demonstrationes circa resolutionem numerorum in quadrata}, 1773)}
\author{Michel Hua\\[2pt]\small Independent researcher, Paris, France\thanks{ORCID 0009-0002-8304-0683. This text, the transcription it reads and the Lean proofs it cites were written by Claude (Anthropic) under the author's direction.}}
\date{23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent In E445, the memoir with his simplified proof of the four-square theorem, Euler states that
for every prime~$N$ and all coefficients $\lambda$, $\mu$, $\nu$ prime to~$N$ there are three squares,
each prime to~$N$, with $N \mid \lambda xx + \mu yy + \nu zz$. We show that this is true exactly for
$N \geq 7$, and give the coefficients for which it fails when $N$ is $2$, $3$ or~$5$. The proof
overlooks that a number which is not a quadratic residue may be a multiple of~$N$. Euler presents the
theorem as an extension of one of Lagrange's, and reports Lagrange as requiring squares prime
to~$N$; Lagrange's statement has no such condition, and his proof uses the value~$0$. If the
squares are only asked not to be all divisible by~$N$, Euler's theorem is true for every prime. Dickson's \emph{History} repeats the
statement and proof without a remark. The four-square theorem is not affected. The two
corrected statements are proved in Lean.
\end{abstract}

\section{The page}\label{sec:page}

\la{Novae demonstrationes circa resolutionem numerorum in quadrata}~\cite{e445,archive} first appeared
in the \emph{Nova acta eruditorum} for 1773 and was reprinted in the \emph{Acta} of the St.~Petersburg
Academy for 1777, part~II (printed 1780), pp.~48--69. We read the reprint, on the scan of the Euler
Archive, and cite its pages; the author has compared the passages used here, on pp.~63--68, with that
scan. The first printing was not consulted. Lagrange had just given the
first proof that every number is a sum of four squares~\cite{lagrange}. Euler reviews it and then
gives a shorter one.

One step of such a proof is to find, for a prime~$N$, a few squares whose sum is divisible by~$N$.
Euler's Theorem~V (§~11, pp.~61--64) does this with three squares, \q{yet so that not all of them can
be divided by it}. From it and the theorem before it he concludes, on p.~64, that all numbers are sums
of four squares or fewer. A scholion follows, and then one more theorem
(Figure~\ref{fig:p64}).

\begin{statement}[E445, scholion (p. 64) and Theorem VI (§ 12, pp. 64--65)]
\textbf{Scholion.} In place of this proposition the celebrated Lagrange brought forward a much more
general theorem [\ldots] He proved that, for any proposed prime number~$A$, two squares $pp$ and $qq$
\emph{prime to it} can always be given, such that the formula $pp - Bqq - C$ becomes divisible by
this prime~$A$, whatever numbers are taken for the letters $B$ and~$C$, provided they are prime
to~$A$. I shall therefore add here the same theorem, somewhat further extended, with a far
easier and plainer proof.

\smallskip\noindent\textbf{Theorem VI.} For any proposed prime number~$N$ one can always exhibit three
squares $xx$, $yy$ and $zz$ \emph{prime to it}, such that the formula $\lambda xx + \mu yy + \nu zz$
becomes divisible by that prime~$N$, provided the coefficients $\lambda$, $\mu$ and~$\nu$ are prime
to~$N$.
\end{statement}

\noindent (Our translation and our emphasis.) Corollary~I (pp.~67--68) adds that one of the squares,
if prime to~$N$, may be chosen at will.

\begin{figure}[ht]
\centering
\includegraphics[width=0.66\textwidth]{fig-p64.png}
\caption{E445, p.~64 of the St.~Petersburg printing: the scholion on Lagrange and the beginning of
Theorem~VI. Facsimile from the scan of the Euler Archive~\cite{archive}.}\label{fig:p64}
\end{figure}

\section{Where it fails}\label{sec:fails}

The squares prime to~$5$ leave the remainders $1$ and~$4$, that is $\pm1$. A sum of three numbers
$\pm1$ is $\pm1$ or~$\pm3$, never a multiple of~$5$. So $xx + yy + zz$ is divisible by~$5$ only if
one of the three squares is, and Theorem~VI is false for $N = 5$ and $\lambda = \mu = \nu = 1$. For
$N = 3$ every square prime to~$N$ leaves~$1$, and $xx + yy + 2zz$ leaves $1 + 1 + 2 = 4$, not a
multiple of~$3$. For $N = 2$ a sum of three odd squares is odd. These are the only primes for which
the theorem fails.

\begin{theorem}\label{thm:main}
Let $N$ be a prime. The statement of Theorem~VI holds for~$N$ if and only if $N \geq 7$. More
precisely, for $\lambda$, $\mu$, $\nu$ prime to~$N$, squares as in the theorem fail to exist exactly
in these cases:
\begin{itemize}
\item $N = 2$;
\item $N = 3$, unless $\lambda \equiv \mu \equiv \nu \pmod 3$;
\item $N = 5$ and $\lambda^2 \equiv \mu^2 \equiv \nu^2 \pmod 5$.
\end{itemize}
\end{theorem}

\begin{proof}
For $N = 2$ the value is a sum of three odd numbers, hence odd. For $N = 3$ the squares leave~$1$, and
$\lambda + \mu + \nu$ with terms $\pm1$ is divisible by~$3$ only if the three are equal. For $N = 5$
the question is whether $\pm\lambda \pm \mu \pm \nu$ can be made divisible by~$5$. If
$\lambda^2 \equiv \mu^2 \equiv \nu^2$, these sums are $\pm\lambda$ and~$\pm3\lambda$, so it cannot. Otherwise,
since $1$ and~$4$ are the only nonzero squares, two of the coefficients agree up to sign and the third
is, up to sign, the double of these; and $1 + 1 - 2 = 0$.

Let $N \geq 7$; congruences are modulo~$N$. The numbers $\lambda x^2$ take $\frac12(N+1)$ values,
and so do the numbers $-\mu y^2 - \nu$. Since $N + 1 > N$, a value is common, and there are $x$, $y$
with
\[ \lambda x^2 + \mu y^2 + \nu \equiv 0. \]
If neither is~$0$, take $z = 1$. They are not both~$0$, because $\nu \not\equiv 0$. By symmetry we may
suppose $y \equiv 0$, so that $\lambda x^2 + \nu \equiv 0$ with $x \not\equiv 0$. For every~$t$,
\begin{equation}\label{eq:id}
\lambda\bigl(x(\mu t^2 - \lambda)\bigr)^2 + \mu(2\lambda x t)^2 + \nu(\mu t^2 + \lambda)^2
= (\mu t^2 + \lambda)^2(\lambda x^2 + \nu) \equiv 0 .
\end{equation}
The three squares on the left are prime to~$N$ as soon as $t \not\equiv 0$ and
$\mu^2t^4 \not\equiv \lambda^2$. If this failed for both $t = 1$ and $t = 2$, we should have
$\mu^2 \equiv \lambda^2 \equiv 16\mu^2$, hence $15\mu^2 \equiv 0$, which is impossible for a
prime $N \geq 7$.
\end{proof}

\begin{remark}
A count explains the bound. The conic $\lambda x^2 + \mu y^2 + \nu z^2 = 0$ has $N + 1$ points over
the field with $N$ elements, for $N$ odd. Each of the lines $x = 0$, $y = 0$, $z = 0$ meets it in at
most two, so at most six points have a zero coordinate, and $N + 1 > 6$ from $N = 7$ on. For $N = 5$
the conic has exactly six points, and the theorem fails when all of them lie on the three lines.
\end{remark}

Corollary~I holds whenever Theorem~VI does, for the same $N$ and the same coefficients: its proof
multiplies a solution by a number prime to~$N$, which is correct.

\section{The gap in the proof}\label{sec:gap}

Euler supposes that no such squares exist and lets $a$, $b$, $c$, \ldots\ be the $\frac12(N-1)$
residues, the remainders of the squares prime to~$N$. He takes $m$ and~$n$ with
$\lambda m \equiv -\mu$ and $\lambda n \equiv -\nu$, so that $a \equiv mb + nc$ is impossible for
residues $a$, $b$, $c$. Step~3° (p.~66) reads:
\begin{quote}
Since therefore this formula $mb + nc$ is not equal to~$a$, and so is not found in the class of
residues [\ldots], it will necessarily be found in the other class, of non-residues.
\end{quote}
But there is a third possibility, $mb + nc \equiv 0$, and the hypothesis, which speaks only of squares
prime to~$N$, does not exclude it. For $N = 5$ and $\lambda = \mu = \nu = 1$ one has $m = n = 4$, and
the residues $1$ and~$4$ give $m + n = 8 \equiv 3$, a non-residue, but $4m + n = 20 \equiv 0$.

The rest is sound for $N \geq 5$. The $\frac12(N-1)$ numbers $ma + n$, $mb + n$, \ldots\ would be all the
non-residues. Multiplied by a residue~$d$ they are again all the non-residues, now in the form
$ma + nd$, $mb + nd$, \ldots, so adding $\omega = n(d - 1)$ to a non-residue gives a
non-residue. If $d \neq 1$, repeated addition of~$\omega$ reaches every remainder, which is absurd.
Euler notes the condition $d \neq 1$ (p.~67), but not that for $N = 3$ there is no such residue; for
$N = 2$ the two classes of $\frac12(N-1)$ numbers make no sense.

The proof of Theorem~V has the same plan but not the gap. There Euler denies that any three squares
\emph{not all} divisible by~$N$ have a sum divisible by~$N$, and he draws the consequence himself:
\q{much less, then, will two such squares be given} (p.~63). This is what excludes the zero.
Carried over to Theorem~VI, it gives a correct theorem.

\begin{proposition}\label{prop:weak}
Let $N$ be any prime and let $\lambda$, $\mu$, $\nu$ be prime to~$N$. There are three squares $xx$,
$yy$, $zz$, not all divisible by~$N$, such that $N \mid \lambda xx + \mu yy + \nu zz$.
\end{proposition}

\begin{proof}
For $N \geq 5$, suppose there are none. Then $mb + n$ is not a residue for any residue~$b$. Nor
is it~$0$, since $mb + n \equiv 0$ means $\mu b + \nu \equiv 0$, a solution with $x = 0$. So it
is a non-residue, and Euler's argument goes through as above. For $N = 2$ take $1$, $1$, $0$. For
$N = 3$ the coefficients are~$\pm1$: if two of them are opposite, take $1$ and~$1$ for these and
$0$ for the third; otherwise all three are equal, and $1$, $1$, $1$ will do.
\end{proof}

\section{What Lagrange had proved}\label{sec:lagrange}

Lagrange's theorem reads as follows (\emph{Œuvres}, vol.~3, p.~198~\cite{lagrange}):
\begin{quote}
\emph{Si $A$ est un nombre premier et que $B$ et $C$ soient des nombres quelconques positifs ou
négatifs non divisibles par $A$, je dis qu'on pourra toujours trouver deux nombres $p$ et $q$ tels que
le nombre $p^2 - Bq^2 - C$ soit divisible par $A$.}
\end{quote}
Nothing is said of $p$ and~$q$ being prime to~$A$, and the proof does not claim it. It begins with
the case where some $Bq^2 + C$ is divisible by~$A$: there one has only \q{à prendre $p$ divisible par
$A$, ou bien $p = 0$}. Later (p.~200) it also allows $q = 0$. The words \la{ad illum prima} in the
scholion of E445 are therefore Euler's addition, and they make the statement false: for $B = C = 1$
and $A = 5$, the number $p^2 - q^2 - 1$ is not divisible by~$5$ when $p$ and~$q$ are both
prime to~$5$, whereas $p = 1$, $q = 0$ satisfies Lagrange's theorem.

Proposition~\ref{prop:weak} is Lagrange's theorem in Euler's symmetric form. In a solution with, say,
$z$ prime to~$N$, one may make $z \equiv 1$ and divide by~$\lambda$. The part of Theorem~VI that
goes beyond Lagrange is thus the part that needs $N \geq 7$.

\section{Consequences and later readers}\label{sec:later}

The four-square theorem does not depend on Theorem~VI. Euler has already drawn it from Theorem~V on
p.~64, and what the argument needs is that the squares are not all divisible by~$N$.

Dickson's \emph{History}~\cite[vol.~II, p.~282]{dickson} reports the theorem in these terms: if $N$ is
a prime not dividing the given integers, \q{we can find integers $x$, $y$, $z$ not divisible by~$N$}
such that the form is divisible by~$N$. He then summarises the proof, with the inference that
$mb + n$ \q{is a non-residue}, and mentions no exception. His account of Lagrange's theorem (p.~280) is
correct, with $p = 0$ allowed. The reprint of 1849~\cite[pp.~546--547]{ca} and the
translations of J.~Bell~\cite{bell} and A.~Aycock~\cite{aycock} have no note on the point. Nor has the
\emph{Opera omnia}~\cite{oo}: Rudio prints the scholion, the theorem and its proof (pp.~234--237) with
no remark on them beyond two cross-references to other memoirs of Euler, and the page of his preface that
describes the argument of the memoir (p.~XXVIII) does not mention Theorem~VI. We read these pages in an
online preview, which does not show p.~238, the end of the memoir. E.~T.~Bell's partial translation in
Smith's \emph{Source Book}~\cite[pp.~91--94]{smith} stops at the corollary of Theorem~V. Its statement of that theorem (p.~93) has \q{3 squares}
\q{not divisible by~$N$} for Euler's \la{neque tamen singula}, \q{yet not all}; read literally, this is the false case
$\lambda = \mu = \nu = 1$, $N = 5$ of Section~\ref{sec:fails}, but the proof below it has \q{not all divisible}. Boucard's
article on Lagrange and the four-square theorem~\cite{boucard}, which compares his proof with Euler's,
does not mention Theorem~VI. We have not found the
exceptions stated elsewhere, but we have not read the whole literature on the memoir.

\section{The Lean check}\label{sec:lean}

The file \lean{NumberTheory}{E445} in
\href{https://github.com/Commutator-IO/EulerArchivesProofs}{EulerArchivesProofs}, built on
Mathlib~\cite{mathlib}, contains:
\begin{itemize}
\item \decl{theorem_six} and \decl{corollary_one}: Theorem~VI and its Corollary~I for $N \geq 7$;
\item \decl{fails_two}, \decl{fails_three}, \decl{fails_five}: the counterexamples;
\item \decl{three_iff} and \decl{five_iff}: the failing coefficients for $N = 3$ and $N = 5$;
\item \decl{theorem_six_iff}: the first statement of Theorem~\ref{thm:main};
\item \decl{theorem_six_weak}: Proposition~\ref{prop:weak}, by the pigeonhole argument of
Section~\ref{sec:fails} and not by Euler's.
\end{itemize}
The central statement reads:
\begingroup\footnotesize
\begin{verbatim}
def Represents (N : ℕ) (l m n : ℤ) : Prop :=
  ∃ x y z : ℤ, ¬(N : ℤ) ∣ x ∧ ¬(N : ℤ) ∣ y ∧ ¬(N : ℤ) ∣ z ∧
    (N : ℤ) ∣ l * x ^ 2 + m * y ^ 2 + n * z ^ 2

def TheoremSix (N : ℕ) : Prop :=
  ∀ l m n : ℤ, ¬(N : ℤ) ∣ l → ¬(N : ℤ) ∣ m → ¬(N : ℤ) ∣ n → Represents N l m n

theorem theorem_six_iff {N : ℕ} (hN : N.Prime) : TheoremSix N ↔ 7 ≤ N
\end{verbatim}
\endgroup
\noindent The links point to commit \texttt{\leancommit}. The file contains no \texttt{sorry} and adds
no axiom. For $N = 2$ it checks the coefficients $1$, $1$, $1$ only; the others are odd too, and the
case is the same. The remark on the conic, the repair of Euler's own argument in Section~\ref{sec:gap}
and the comparison with Lagrange in Section~\ref{sec:lagrange} are not formalised.


{\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}
\bibitem{e445} L.~Euler, Novae demonstrationes circa resolutionem numerorum in quadrata (E445),
\emph{Nova acta eruditorum} (1773), 193--211 (not consulted); reprinted in \emph{Acta academiae
scientiarum imperialis Petropolitanae} 1777, part~II (1780), 48--69.
\bibitem{archive} The Euler Archive, University of the Pacific, record of E445,
\url{https://scholarlycommons.pacific.edu/euler-works/445/}.
\bibitem{ca} L.~Euler, \emph{Commentationes arithmeticae collectae}, ed.\ P.~H.~Fuss and N.~Fuss,
vol.~1, Academia scientiarum, St.~Petersburg, 1849; E445 at pp.~538--548.
\bibitem{oo} L.~Euler, \emph{Commentationes arithmeticae}, vol.~2, ed.\ F.~Rudio, \emph{Opera omnia},
ser.~I, vol.~3, Teubner, Leipzig and Berlin, 1917; E445 at pp.~218--238 (pp.~234--237 and XXVIII read).
\bibitem{lagrange} J.-L.~Lagrange, Démonstration d'un théorème d'arithmétique, \emph{Nouveaux Mémoires
de l'Académie royale des Sciences et Belles-Lettres de Berlin}, année 1770 (1772), 123--133; read in
\emph{Œuvres de Lagrange}, ed.\ J.-A.~Serret, vol.~3, Gauthier-Villars, Paris, 1869, 189--201,
\url{https://archive.org/details/oeuvresdelagrang03lagr}.
\bibitem{dickson} L.~E.~Dickson, \emph{History of the Theory of Numbers}, vol.~II,
\emph{Diophantine Analysis}, Carnegie Institution of Washington, 1920.
\bibitem{bell} L.~Euler, New demonstrations about the resolution of numbers into squares, translated by
J.~Bell, 2008, \href{https://arxiv.org/abs/0806.0104}{arXiv:0806.0104}.
\bibitem{aycock} L.~Euler, \emph{Novae demonstrationes circa resolutionem numerorum in quadrata},
German translation by A.~Aycock, typeset by M.~Gluth, Johannes Gutenberg-Universität Mainz.
\bibitem{smith} L.~Euler, Proof that every integer is a sum of four squares, partial translation of E445 by
E.~T.~Bell, in D.~E.~Smith, \emph{A Source Book in Mathematics}, McGraw-Hill, New York, 1929, 91--94,
\url{https://archive.org/details/sourcebookinmath1929smit}.
\bibitem{boucard} J.~Boucard, Lagrange and the four-square theorem, \emph{Lettera Matematica} 2 (2014),
59--66, \href{https://doi.org/10.1007/s40329-014-0052-2}{doi:10.1007/s40329-014-0052-2}.
\bibitem{mathlib} The mathlib Community, The Lean mathematical library, in \emph{Proceedings of the
9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, 367--381,
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.
\end{thebibliography}
}
\end{document}